\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=156mm,textheight=235mm,centering,headsep=7mm]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[expansion=false,nopatch=footnote]{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194865}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered,unicode]{hyperref}
\hypersetup{pdftitle={Cochran's parafree quotient and the sliceness of 2-links in S4},
  pdfauthor={Chuanming Zha and Jingyuan Zhang},
  pdfsubject={A consequence of the proposed strong parafree theorem for Kirby Problem 4.40},
  pdfkeywords={2-links, sliceness, parafree groups, lower central series, concordance}}
\newtheorem{corollary}{Corollary}[section]
\newtheorem{theorem}[corollary]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[corollary]{Definition}
\newtheorem{proposition}[corollary]{Proposition}
\newtheorem{groupinput}[corollary]{Group-theoretic input}
\theoremstyle{remark}
\newtheorem{remark}[corollary]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{F_m}
\newcommand{\Ab}{\mathrm{ab}}
\newcommand{\cdZ}{\operatorname{cd}_{\Z}}
\newcommand{\ncl}[2]{\langle\!\langle #1\rangle\!\rangle_{#2}}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\cond}[1]{\textup{(C#1)}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\axv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\allowdisplaybreaks[1]

\title[Cochran's quotient and the sliceness of 2-links]{Cochran's parafree quotient\\
  and the sliceness of \texorpdfstring{$2$}{2}-links in \texorpdfstring{$S^4$}{S4}}

\author{Chuanming Zha}
\address{Chuanming Zha, University of Edinburgh}
\email{s2293297@ed.ac.uk}
\author{Jingyuan Zhang}
\address{Jingyuan Zhang, The University of Texas at Austin}
\email{andy0131@utexas.edu}

\begin{document}

\begin{abstract}
We show that the first assertion of Theorem~1.1 in the recent
preprint of Tursunbaev and Ignatev implies that every smooth
$2$-link in $S^4$ is smoothly slice. In 1984 Cochran proposed
applying his slicing criterion to the maximal residually nilpotent
quotient of the link group. He identified finite presentability of
this quotient as the main obstacle. The proposed theorem applies to
finitely generated parafree groups and supplies the required homology
vanishing. We have formalized a proof of smooth sliceness in Lean~4
for links with at least two components.
\end{abstract}
\maketitle
\markboth{Jingyuan Zhang and Chuanming Zha}{Cochran's quotient and the sliceness of 2-links}

\section{Introduction}\label{sec:intro}

Does every smooth link of $2$-spheres in $S^4$ bound disjoint smooth
$3$-balls in $D^5$? This is Kirby Problem~4.40
\cite[pp.~222--223]{K3}. We combine Cochran's approach
\cite[Theorem~3.6 and pp.~397--398]{C84} with the recent preprint of
Tursunbaev and Ignatev \cite{TI} to obtain the following conditional
answer.

\begin{corollary}\label{cor:slice}
Assume the first assertion of Theorem~1.1 of Tursunbaev and Ignatev
\cite{TI}. Then every smooth $2$-link in $S^4$ is smoothly slice.
More precisely, for any such link
$L=L_1\sqcup\cdots\sqcup L_m\subset S^4=\partial D^5$, there are
pairwise disjoint smooth proper embeddings
$d_i\colon D^3\hookrightarrow D^5$ with $d_i(\partial D^3)=L_i$
for $1\leq i\leq m$.
\end{corollary}

Here a $2$-link is an ordered collection of $m\geq1$ disjoint,
smoothly embedded, oriented $2$-spheres. A smooth proper embedding
meets the ambient boundary transversely along its own boundary.
Kervaire's theorem \cite[Th\'eor\`eme~III.6]{Kervaire} gives a slice
ball for each component separately. For $m>1$ the difficulty is to
choose these balls simultaneously so that they are disjoint.

Ionin, Ivanov, Kuzminskiy and Mikhailov prove the strong parafree
conjecture \cite[Corollary~B.2]{IIKM}. As a corollary of their
Theorem~E and Cochran's criterion, they obtain the same sliceness result
\cite[Theorem~F(ii) and \S9.4]{IIKM}.

We obtained Corollary~\ref{cor:slice} independently after reading
the preprint of Tursunbaev and Ignatev \cite{TI}. Our
\href{https://github.com/erertertet/2link/commit/00f724ecaf77873da57fa7ae82299fd85e6ebf53}{Lean formalization}
was already under way on 20 December 2026, a day before Ionin
et al.\ submitted their preprint to arXiv.

This note is an early announcement of our observation
that the strong parafree conjecture makes Cochran's criterion
applicable to every smooth $2$-link in $S^4$. In spring 2027, we plan to expand
this note in conjunction with Jingyuan Zhang's undergraduate thesis
on surface concordance.

\subsection*{Cochran's approach}
Let $G=\pi_1(S^4\setminus L)$. If $L$ bounds disjoint slice balls,
inclusion induces a homomorphism from $G$ to the fundamental group
of the complement of the balls. In 1984 Cochran showed how to
reverse this reasoning. To prove sliceness, it suffices to find a
homomorphism from $G$ whose image normally generates an $m$-component
higher-dimensional link group satisfying two homology conditions
\cite[Theorem~3.6]{C84}. We state the precise criterion in
Section~\ref{sec:criterion}.

For instance, a surjection from $G$ onto the free group $\F$ of
rank $m$ would suffice. But Cochran exhibited a two-component slice
link whose group admits no surjection onto $F_2$
\cite[Example~4.3]{C84}. He proposed instead a quotient available
for every link, obtained by killing precisely the elements of $G$
that map to the identity in every nilpotent quotient
\cite[pp.~397--398]{C84}. Denote this maximal residually nilpotent
quotient by $P$.

Cochran identified \emph{finite presentability of $P$} as the main
obstacle \cite[p.~398]{C84}. Compactness of the smooth link exterior
gives a finite presentation of $G$. Its generators descend to a
finite generating set for $P$, but why should finitely many additional
relations suffice to present $P$?

To answer this question, we use two properties of $P$.
Its lower central quotients agree with those of $\F$, and together
they detect every nonidentity element of $P$. These two
properties make $P$ \emph{parafree}. The first assertion of
Tursunbaev and Ignatev's theorem applies to finitely generated
parafree groups. As we explain next, its homological conclusions imply finite presentability.

\section{Algebraic background}\label{sec:algebra}

\subsection{The parafree quotient}
For any group $A$, write
\[
 \gamma_1 A=A,\qquad \gamma_{n+1}A=[A,\gamma_n A],\qquad
 \gamma_\omega A=\bigcap_{n\geq1}\gamma_n A .
\]
The subgroups $\gamma_n A$ form the lower central series of $A$.
Thus Cochran's projection is
\[
 q\colon G\twoheadrightarrow P=G/\gamma_\omega G .
\]
Following Baumslag \cite{Baumslag}, a group $A$ is \emph{parafree
of rank $m$} if it is residually nilpotent, meaning
$\gamma_\omega A=1$, and
\[
 A/\gamma_n A\cong \F/\gamma_n\F \qquad (n\geq1).
\]

\begin{proposition}[{\cite[p.~397]{C84}}]\label{prop:parafree}
The quotient $P$ is finitely generated and parafree of rank $m$.
\end{proposition}

\begin{proof}
Let $\nu(L)$ be a closed tubular neighbourhood of $L$ and set
$E_L=S^4\setminus\interior\nu(L)$. The link complement deformation
retracts onto $E_L$,
so $G=\pi_1(E_L)$. Compactness and smoothness give $E_L$ the
homotopy type of a finite CW complex. Hence $G$ is finitely presented
and $P$ is finitely generated.

Choose based meridians to define a map
$\bigvee_{i=1}^m S^1\to E_L$. By Alexander duality the meridians
form a basis of $H_1(E_L;\Z)$ and $H_2(E_L;\Z)=0$. The map therefore
induces an isomorphism on $H_1$ and a surjection on $H_2$ with
integral coefficients. Stallings' theorem \cite{Stallings} gives
the first of the isomorphisms
\[
 \F/\gamma_n\F \xrightarrow{\ \cong\ } G/\gamma_nG
 \xrightarrow{\ \cong\ } P/\gamma_nP .
\]
The second follows from $q^{-1}(\gamma_nP)=\gamma_nG$, since
$q$ is surjective and $\ker q\subseteq\gamma_nG$ for all $n$.
Intersecting these preimages gives
$q^{-1}(\gamma_\omega P)=\ker q$, so $\gamma_\omega P=1$.
\end{proof}

\subsection{From homology to finite presentability}
Baumslag constructed nonfree parafree groups in 1967 \cite{Baumslag},
hoping to find one of cohomological dimension one. The Stallings--Swan
theorem rules this out, since every group of cohomological dimension
one is free \cite[p.~1]{TI}. Which other homological properties of
free groups do parafree groups retain?

The \emph{weak parafree conjecture}, posed by Baumslag and recorded
as Problem~17.90 in the \emph{Kourovka Notebook} \cite[p.~1]{TI},
asserts that every finitely generated parafree group has vanishing
integral second homology. The \emph{strong parafree conjecture},
recorded by Cochran in 1987 \cite{C87}, adds a bound on cohomological
dimension. This is the assertion we assume in Corollary~\ref{cor:slice}.

\begin{groupinput}[{\cite[Theorem~1.1, first assertion]{TI}}]\label{thm:ti}
Every finitely generated parafree group $A$ satisfies
\[
 H_2(A;\Z)=0 \qquad\text{and}\qquad \cdZ A\leq2 .
\]
\end{groupinput}

As Tursunbaev and Ignatev observe \cite[p.~1]{TI}, these two
conclusions together imply finite presentability. Indeed, Fisher
and S\'anchez-Peralta \cite[Corollary~4.9]{FSP26} show that for a
finitely generated parafree group of integral cohomological dimension
at most two, vanishing of $H_2(A;\Z)$ is equivalent to
\emph{coherence}. This means that every finitely generated subgroup
of $A$ is finitely presented. Taking $A$ itself as the subgroup
gives the desired finite presentation.

\section{Cochran's slicing criterion}\label{sec:criterion}

Write $w(A)$ for the least number of elements that normally generate
$A$, and $\ncl{S}{A}$ for the normal closure of a subset $S$ in $A$.

\begin{definition}[{\cite[\S 2, p.~390]{C84}}]
An \emph{$m$-component higher-dimensional link group} is a group $A$
satisfying the following conditions.
\begin{center}
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\cond{1} & $A$ is finitely presented & \cond{2} & $H_1(A;\Z)\cong\Z^m$ \\
\cond{3} & $H_2(A;\Z)=0$             & \cond{4} & $w(A)=m$
\end{tabular}
\end{center}
\end{definition}

\begin{theorem}[Cochran {\cite[Theorem~3.6, p.~393]{C84}}]\label{thm:cochran}
Suppose there is a homomorphism $\phi\colon G\to A$ to an
$m$-component higher-dimensional link group such that
\[
 \ncl{\phi(G)}{A}=A,\qquad H_3(A;\Z/2)=0,\qquad H_4(A;\Z)=0 .
\]
Then $L$ is slice.
\end{theorem}

\begin{proof}[Proof of Corollary~\ref{cor:slice}]
Take $\phi=q$ and $A=P$. By Proposition~\ref{prop:parafree},
the group $P$ satisfies the hypotheses of the group-theoretic
input~\ref{thm:ti}. Assuming that input, the coherence argument
above proves \cond{1}, and $H_2(P;\Z)=0$ gives \cond{3}.

Taking $n=2$ in the lower central quotient isomorphisms gives
$P^{\Ab}\cong\Z^m$, proving \cond{2}. The meridians normally
generate $G$ by van Kampen's theorem, since gluing $\nu(L)$ back
to $E_L$ recovers the simply connected $S^4$. Their images normally
generate $P$, and
any normal generating set must generate $\Z^m$ after abelianization.
Thus $w(P)=m$, proving \cond{4}.

Finally, $q$ is surjective, so $\ncl{q(G)}{P}=P$. The bound
$\cdZ P\leq2$ gives a projective resolution of the trivial
$\Z P$-module $\Z$ of length at most two. Hence homology vanishes
in degrees above two with any coefficients. In particular,
$H_3(P;\Z/2)=H_4(P;\Z)=0$. Theorem~\ref{thm:cochran} now gives
the disjoint smooth slice balls.
\end{proof}

\begin{remark}[Smoothness]
Cochran defines sliceness in the smooth category \cite[p.~389]{C84}.
Even locally flat topological slice balls would suffice here.
Extend them by the product cylinders $L_i\times[0,1]$ in an outer
collar of $D^5$. The extended embedding is smooth near the new
boundary. Applying Daher and Powell \cite[Theorem~A]{DP} to the
disjoint union of the balls gives an arbitrarily small homotopy
relative to the boundary to a smooth embedding. Its components are
therefore disjoint smooth balls with the prescribed boundary.
\end{remark}

\section*{Comparison with the Lean formalization}

The Lean~4 source code is available at
\url{https://github.com/erertertet/2link.git}.
For $m\geq2$, the
\href{https://github.com/erertertet/2link/tree/8dc16e7d5dfa009a70ecb1e9d14773659cda6c81}{version cited here}
(revision \texttt{8dc16e7}) proves smooth sliceness and smooth
concordance of any two $2$-links with the same number of components.

\section*{Acknowledgments}
Jingyuan Zhang first encountered this problem while working under
the supervision of Professor Maggie Miller at The University of Texas
at Austin. We arrived at Corollary~\ref{cor:slice} while discussing
the problem with ChatGPT Astra. We also used AI to produce an initial
draft of this paper, which we then revised. We thank Professor Miller for her
advice on this result. We plan to include this argument in Jingyuan
Zhang's undergraduate thesis.

\end{document}